\pdftrailerid{}

\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[letterpaper,left=1.03in,right=1.03in,top=0.99in,bottom=1.0in,headheight=14pt,headsep=16pt]{geometry}
\usepackage{graphicx,xcolor,caption,fancyhdr,needspace}
\definecolor{ink}{HTML}{213A40}
\definecolor{sea}{HTML}{006976}
\definecolor{palerule}{HTML}{BACBCB}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-3.0ex \@plus -0.7ex \@minus -.2ex}{1.25ex \@plus .18ex}{\normalfont\Large\bfseries\color{ink}}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}{-2.15ex \@plus -.5ex \@minus -.2ex}{.85ex \@plus .18ex}{\normalfont\large\bfseries\color{ink}}}
\makeatother
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Stationary Gratings for Dissipation and Force Identification},pdfauthor={Mark Gladden - Astra 6.2 Ultra}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\E}{\mathbb E}
\newcommand{\T}{\mathbb T}
\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\dv}{\operatorname{div}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\sd}{\operatorname{sd}}
\newcommand{\osc}{\operatorname{osc}}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\title{Stationary Gratings for Dissipation and Force Identification}
\author{Mark Gladden - Astra 6.2 Ultra\\[2pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\thispagestyle{plain}
\noindent{\sffamily\small\bfseries\color{sea}STOCHASTIC ANALYSIS\quad\textperiodcentered\quad NONEQUILIBRIUM DYNAMICS}\par
\vspace{.8em}
\noindent{\normalfont\bfseries\color{ink}\fontsize{25}{28}\selectfont
 Stationary Gratings for Dissipation\\and Force Identification\par}
\vspace{.6em}
\noindent{\large Mark Gladden - Astra 6.2 Ultra}\par
\vspace{.18em}\noindent{\small EQP.ai research laboratory}\par
\vspace{.6em}\noindent{\color{palerule}\rule{\linewidth}{.65pt}}\par
\begin{abstract}
A conservative periodic potential can expose dissipation that is invisible in unperturbed stationary positions. For a smooth interacting overdamped diffusion on a torus with known common scalar diffusivity, a grating of dimensionless depth two suffices. Two signed one-body density harmonics recover the unperturbed entropy production with error quadratic in the pitch after rescaling. For known variable diffusion, the exact joint density gives a first-order drift reconstruction in the flat root-mean-square norm. This rate is sharp over a bounded Lipschitz class. Prescribed weak tests instead identify the coefficients of any fixed linearly independent finite force library at sufficiently fine pitch. For diagonal mobility, a fundamental sine measures the current correction missed by the even readout. At positive mass we prove two separate results. Two finite pitches meet a certified absolute-error budget in a specified driven rotor pair under explicit photon and trajectory assumptions. In a triangular kinetic model a fixed longitudinal potential identifies a sufficiently small band-limited shear from paired position harmonics. Every linearized gain is positive, but admitting one omitted frequency makes the bare heat ambiguous at every sufficiently small data vector. Neither kinetic result establishes a general two-harmonic calorimeter or laboratory feasibility.
\end{abstract}

\section{What a stationary intervention can reveal}

A pair of rotors can circulate in configuration space without either rotor carrying a mean current at any angle. Indeed, fix a positive density $\pi(x_1,x_2)$ and put
$J=\gamma(\partial_2\psi,-\partial_1\psi)$ with $\gamma\ne0$ for a nonconstant periodic stream function $\psi$. Both coordinate flux marginals vanish, yet the drift
$b=D\nabla\log\pi+J/\pi$ dissipates strictly more than the gradient drift with the same $\pi$. Even exact knowledge of the passive two-body density cannot distinguish them. We ask which \emph{stationary} data distinguish their powers if the observer can first add a known conservative force.

For the scalar diffusion, the intervention is the potential $-a\sum_i\cos(qx_i)$ in units of thermal energy. At depth $a=2$ one measures the mean of $1-3\cos(2qx_i)-\cos(3qx_i)$, summed over coordinates. The two amplitudes must retain their signs in the phase reference of the applied grating. Intensity magnitudes do not suffice. Theorem~\ref{th:scalar} shows why this statistic contains the unperturbed power, although its leading cell mean is zero. A pair of exact generator identities extracts the contrast before it vanishes in the homogenization limit. No two-time data or response derivative enters the statistic.

A different experiment measures the full joint density under the same grating. Its logarithmic derivative after removal of the known Boltzmann factor has a pitch-independent integral bound. This permits a Fourier inverse for correlated noise and gives a rank guarantee for finite force libraries (Section~\ref{sec:tensor}). For diagonal mobility an additional fundamental harmonic measures the circulation missed by the two higher modes. Section~\ref{sec:inertia} explains why averaging for a long time cannot turn a positive-mass model into an overdamped one. Sections~\ref{sec:benchmark} and~\ref{sec:optical} test the original statistic at finite mass and finite resolution against a known power. Section~\ref{sec:shear} treats a different positive-mass question, that of recovering an unknown shear with a single bounded grating and \emph{joint} position observations.

Stationary time reversal gives the target functional \cite[Theorem~4.1]{dcp}, and equal-time density-field formulae for dissipation are known for specified dynamics \cite{bross}. Potential-induced changes in occupation, their inverse for an unknown potential at fixed driving \cite{maes}, and wavelength-dependent static responses in sheared and homogeneous driven systems \cite{zhang,gao} are precedents. Multiscale transport coefficients can be obtained from cell equations in considerably more general landscapes \cite{duncan}. Here the forcing is a prescribed potential acting on an unknown drift. The target is a property of the system \emph{without} that potential.

\section{Two signed modes in a scalar diffusion}\label{sec:scalar}
All tori have period $2\pi$ and carry normalized Haar volume. Take $D>0$ known and $b\in C^\infty(\T^n;\R^n)$ fixed. All coordinates are even under time reversal, all are probed, and the noises are independent. Let $L=D\Delta+b\cdot\nabla$ and let $\pi$ be its unique stationary density. Uniform ellipticity gives smoothness and strict positivity. With $J=\pi b-D\nabla\pi$, the stationary path entropy rate in Boltzmann units is
\begin{equation}
 \sigma_0=\int\frac{|J|^2}{D\pi}
 =\frac1D\E_\pi[|b|^2+D\,\dv b].\label{eq:heat}
\end{equation}
For the periodic version of the path formula, the stationary reversed drift is $-b+2D\nabla\log\pi$. The forward and reversed drifts thus differ by $2J/\pi$. With covariance $2DI$, the change-of-drift relative entropy per unit time is $\E_\pi|2J/\pi|^2/(4D)$ (all coefficients are bounded on the torus). Also $\int J\cdot\nabla\log\pi=0$ by stationarity. Expanding the remaining $\int J\cdot b/D$ proves the second expression. A heat rate in units of thermal energy requires an isothermal model of the entire intended system in the specified laboratory bath.

Write $I_j$ for the modified Bessel functions and set $m=I_1(a)/I_0(a)$, $\kappa=I_0(a)^{-2}$. Let $q$ be a positive integer, so the spatial pitch is $2\pi/q$, and let $\E_q$ denote expectation at stationarity under drift $b_i-Daq\sin(qx_i)$. This Einstein coupling to a dimensionless potential is part of the experiment.
\begin{theorem}\label{th:scalar}
For $a>0$ fixed, $c=\cos y$ and $G_a(y)=-c+2a-3ac^2+a^2(c-c^3)$,
\begin{equation}
 \frac{Dq^2}{m}\E_q\sum_{i=1}^nG_a(qx_i)
   =\sigma_0+O_{b,D,n,a}(q^{-2})\qquad(q\in\mathbb N,\ q\to\infty).\label{eq:main}
\end{equation}
At $a=2$, $G_2=1-3\cos(2y)-\cos(3y)$.
\end{theorem}

\begin{proof}
Set $\epsilon=q^{-1}$, $y=qx$, $s_i=\sin y_i$. Evaluation of a smooth periodic test $F(x,y)$ on the diagonal $y=qx$ gives the generator
$\epsilon^{-2}L_0+\epsilon^{-1}L_1+L_2$, with
\[
 L_0=D(\Delta_y-a s\cdot\nabla_y),\quad
 L_1=2D\sum_i\partial_{x_i y_i}+b\cdot\nabla_y-Da s\cdot\nabla_x,\quad L_2=L_x .
\]
Write $\overline{F}$ for the fast mean against the product weight
$W(y)=I_0(a)^{-n}\exp(a\sum_i\cos y_i)$. It is the unique stationary fast density. For each smooth $F$ solve $L_0h=F-\overline F$ with $\overline h=0$. The solution is smooth jointly in $x,y$ by elliptic inversion on the compact cell. Stationarity gives the exact estimate
\[
 \E_q(F-\overline F)=-\epsilon\E_q L_1 h-\epsilon^2\E_q L_2h=O(\epsilon).
\]
If $F$ is even under simultaneous reversal of $y$, so is $h$, and $L_1h$ is odd. Its mean vanishes. Applying the same estimate to it improves the error for even $F$ to $O(\epsilon^2)$.

To replace the slow marginal, let $\chi_i=\chi(y_i)$ be odd periodic with
$1+\chi'=e^{-a\cos y}/I_0(a)$. Then $L_0\chi_i=Da s_i$. Correcting a slow test $f$ to $f+\epsilon T_f$, where $T_f=\sum_i\chi_i\partial_i f$, cancels the order $\epsilon^{-1}$ terms. The remaining expectation is
$\E_q[Lf+L_1 T_f+\epsilon L_2 T_f]=0$. Product symmetry and integration by parts give $a\overline{s_j\chi_i}=\delta_{ij}\overline{\chi'}$ and $1+\overline{\chi'}=\kappa$. Hence $\overline{Lf+L_1T_f}=\kappa Lf$. Here $Lf+L_1T_f$ is even and $L_2T_f$ is odd. For any slow $v$ solve $\kappa L f=v-\E_\pi v$ on the torus. The preceding even/odd estimates now show $\E_q v=\E_\pi v+O(\epsilon^2)$. In particular the grating changes the effective speed but not the limiting slow law.

Finally, set $t_i=s_i$ and $r_i=D(\cos y_i+\tfrac a2\cos^2 y_i)$. Then $\partial_{y_i}r_i=L_0t_i$ and $L_0 r_i=D^2G_a(y_i)$. The stationary test $r_i$ gives $q^2 D^2 \E_qG_a=-q\E_q b_iL_0t_i$. Testing $b_it_i$ next eliminates the growing term $q\E_q b_iL_0t_i$ and gives exactly
\[
 q^2D^2\E_qG_a(y_i)=\E_q L_1(b_it_i)+\epsilon\E_q[(Lb_i)t_i].
\]
The even term is $(2D\partial_i b_i+b_i^2)\cos y_i-
 Da\sum_j(\partial_j b_i)s_j s_i$. Since $a\overline{s_i^2}=m$ and different sines have zero product mean, its average is $m(b_i^2+D\partial_i b_i)$. The odd term has expectation $O(\epsilon)$. Apply the slow estimate, sum, and use \eqref{eq:heat}. The depth-two simplification follows by expanding $\cos 3y$ and $\cos 2y$.
\end{proof}

For example, a rotor with constant drift $v$ has uniform bare positions for every $v$. Its bare power is $v^2/D$ and \eqref{eq:main} gives a depth-two signed contrast $m v^2/(D^2q^2)+O(q^{-4})$. Resolving that shrinking number distinguishes a circulating rotor from its equilibrium counterpart in the fine-pitch limit, not necessarily at an arbitrary fixed pitch.

For identical particles the sum uses one-body density harmonics of the spatial coordinates, with the same grating on each physical axis. A common rescaling of $D,b$ leaves all stationary images unchanged but rescales $\sigma_0$. Time calibration is indispensable. The bound is not uniform over native drifts whose frequency rises with $q$ or over metastable families with increasingly slow relaxation. Nor is there a sign test at one finite pitch. At equilibrium the exact grating density is proportional to $\pi W(qx)$, and its mean of $G_a$ need not vanish. Adding an unobserved independent driven coordinate can change total heat by any amount without affecting the observed positions.

\paragraph{An interacting test.} Writing the two angles of Section 1 as $(x,y)$, take $\pi\propto\exp[.55\cos(x-y)+.30(\cos x+\cos y)]$, $\psi=\sin(x-y)+.4(\sin x-\sin y)$, $D=.8$ and $\gamma=.65$. Both drifts respect exchange symmetry. Direct quadrature gives $\sigma_0=.75685976$. Stationary forward solves at $a=1$ give $.62824,.71062,.73029,.73961,.74480$ for $q=4,6,8,10,12$, respectively. With $a=2$ the two-mode estimates are $.72128,.73351$ at $q=8,10$. The matched equilibrium example gives $-.55033$ already at $a=1,q=2$. In a separate one-dimensional check take $b=D(f-V')$, $f=.7$, $V=.48\cos x+.22\sin2x$. The exact tilted-periodic profile is proportional to
\[
 e^{-(V+U_q)(x)}\int_0^{2\pi}e^{-ft+(V+U_q)(x+t)}\dd t .
\]
Both evaluation of \eqref{eq:heat} and the mean flux times affinity give $.35770882$ with $D=.8$. The depth-two estimator at $q=8,16,32,64$ gives $.3514531,.3561734,.3573268,.3576134$. The driven statistic is negative at $q=2$ and its equilibrium control is positive ($.1411$) at $q=4$.

Figure~\ref{fig:ring} shows why the sign of the finite-pitch statistic is not by itself an equilibrium test.

\begin{figure}[tbp]
\centering\includegraphics[width=\linewidth]{figures/01-scalar-ring.pdf}
\caption{Signed two-mode readout of the tilted ring at depth $a=2$. \textbf{A.} Filled circles denote the driven readout. Open squares are its equilibrium control. Dashed lines are the respective bare targets ($.357709$ and $0$), not finite-pitch predictions. \textbf{B.} Multiplying the driven error by $q^2$ exposes the residual at the four finest pitches. Points are quadratures of stationary densities, not observations or fitted rates.}\label{fig:ring}
\end{figure}

\paragraph{Limits with many coordinates.} Consider periodic boxes of increasing side length with the same smooth translation-invariant finite-range drift rule, the same $D,a$, and finitely many rotor coordinates per site. Suppose the bare infinite-volume generator has a unique translation-invariant infinitesimally stationary law on smooth cylinder tests. Then \eqref{eq:main} holds per site with $o(1)$ error along joint limits of box side and $q$, without a uniform rate. To see this, extract local weak subsequential limits of slow and fast variables (compact product tori). Fix a finite fast set $S$, a smooth slow cylinder multiplier $H(x)$ and a smooth fast test $g(y_S)$. Multiplying the stationary test $Hg$ by $\epsilon^2$ and passing to a local limit gives $\int H L_{0,S}g=0$. A countable determining class and disintegration in the slow coordinates show that the conditional law on $S$ is invariant for its finite cell generator. Ellipticity identifies it as the product cell weight. Varying $S$ identifies the conditional fast law. Slow cylinder tests $f+\epsilon T_f$ then give the bare infinitesimal stationarity equation after averaging over those cells. Locality bounds every remainder uniformly in box size on this fixed test. Translation invariance and uniqueness identify the slow law. The same compactness argument for ungrated boxes identifies their local averages. Apply the two exact local tests in the proof at a representative site and use translation invariance. For example, let independent transverse angles $Y_i$ diffuse freely, with each $X_i$ driven by a bounded smooth function of neighboring $Y$'s plus independent Brownian noise. On a finite autonomous set of these coordinates a nonzero $X$ Fourier mode decays at least as $e^{-D|k|^2t}$ by conditioning on $Y$. Zero modes mix by free $Y$ diffusion. The finite torus generator determines its semigroup on smooth tests, so this identifies all finite marginals. The uniqueness assumption for the general result is substantive, particularly near coexistence.

\section{Three observation schemes with variable mobility}\label{sec:tensor}
Let $A=A^{\mathsf T}$ be known and smooth, with $\lambda I\le A\le\Lambda I$. At density $p$, write $J[p]=p c-A\nabla p$. The It\^o drift is $c+\dv A$, using row divergence, and the generator is $\dv(A\nabla)+c\cdot\nabla$. The change under $U_q=-a\sum_i\cos(qx_i)$ is $-A\nabla U_q$, including its off-diagonal entries. Hereafter $a>0$ and $c$ are fixed, with $c$ smooth. Write $p_q$ for the grated stationary probability density and $\pi$ for the bare density in this section. Set $p_q=W(qx)u$. Both $W$ and $u$ are positive, and the exact stationary equation is
\begin{equation}
 \dv\{W(qx)[u c-A\nabla u]\}=0 .\label{eq:deweight}
\end{equation}
The equation does not require us to identify a homogenized diffusion tensor.

\subsection{A sharp drift-resolution bound}
Let $P_q$ be the \emph{flat}, unweighted Fourier projection onto $|k|_\infty<q/2$. Use flat norms in the next theorem.
\begin{theorem}\label{th:vector}
From the exact joint $p_q$ alone and the known $A,U_q$, form
\[
 H=-\frac{\dv(W A\nabla u)}{aqp_q},\qquad
 \widehat c_i=2P_q[\sin(qx_i)H].
\]
With $B=(\max W/\min W)^{1/2}\norm{c}_\infty/\lambda$,
\[
 q\norm{\widehat c-c}_2\le 2(1+2n)\norm{\nabla c}_2+
 \frac{2\sqrt n}{a}\big(\norm{\dv c}_2+\norm{c}_\infty B\big).
\]
For $n\ge2$ the order cannot be improved uniformly on a fixed bounded Lipschitz class, already for $A=I$ with the exact bare stationary density given. The It\^o drift is estimated by adding the known $\dv A$ to $\widehat c$.
\end{theorem}
\begin{proof}
Testing \eqref{eq:deweight} with $1/u$ gives
$\int W|\nabla\log u|_A^2=\int Wc\cdot\nabla\log u$,
where $|v|_A^2=v^{\mathsf T}Av$. Weighted Cauchy--Schwarz and ellipticity give $\norm{\nabla\log u}_2\le B$. Expanding $\dv(Wuc)$ now yields
\[
 H=\sum_i\sin(qx_i)c_i-\frac{\dv c+c\cdot\nabla\log u}{aq}.
\]
For $v_i=P_qv_i$ the demodulator returns $v_i$ exactly from $\sum_j\sin(qx_j)v_j$. Squaring the same sine leaves a constant $1/2$, and every unwanted shift is by $\pm2qe_i$ or $\pm qe_i\pm qe_j$ off the open baseband. The modulation and demodulation composed have norm at most $2n$. On the tail use $\norm{(1-P_q)c}_2\le 2\norm{\nabla c}_2/q$, and on the scalar residual use the demodulator norm at most $2\sqrt n$. These are the claimed constants.

For $A=I$, the fields $0$ and $q^{-1}(\sin(qx_2),-\sin(qx_1),0,\ldots)$ have baseline density one. The second is divergence-free and tangent to the level sets of $W$, so both give exactly $p_q=W(qx)$. Their flat distance is $1/q$ and their Lipschitz norms are uniformly bounded. At least one reconstruction error is $\ge1/(2q)$. This compares different systems at different $q$, not the convergence rate of each smooth fixed field.
\end{proof}
Knowing the baseline $\pi$ and its score additionally gives the plug-in
$\widehat\sigma=\int\pi|\widehat c-A\nabla\log\pi|^2_{A^{-1}}$ with
$|\sqrt{\widehat\sigma}-\sqrt{\sigma_0}|
\le(\norm{\pi}_\infty/\lambda)^{1/2}\norm{\widehat c-c}_2$.
There is no corresponding noise bound for the differentiated density. The negative example has heats $0,1/q^2$ and does not prove a sharp minimax exponent for heat.

\subsection{A finite force library without density derivatives}
Suppose $h=A^{-1}c=\sum_{k=1}^d\theta_k B_k$ in a known linearly independent family of smooth vector fields. Use one test per feature, not a separate grating per feature:
\[
 f_j=q^{-1}\sum_i B_{j,i}(x)\sin(qx_i),\quad
 M_{jk}=\E_q[\nabla f_j\cdot A B_k],\quad
 z_j=\E_q[\nabla f_j\cdot A\nabla U_q-\dv(A\nabla f_j)].
\]
\begin{proposition}
$M\theta=z$ exactly at every pitch. For each fixed independent library and bounded smooth underlying force, $M$ is invertible for all sufficiently large $q$.
\end{proposition}
\begin{proof}
The exact equality is stationarity tested against $f_j$. To prove invertibility, let $G_{jk}=\E_q[B_j\cdot A B_k]$. Testing \eqref{eq:deweight} with $\log u$ gives $\int Wu|\nabla\log u|_A^2\le\norm{c}_\infty^2/\lambda$ by Cauchy--Schwarz. Thus $\int|\nabla u|$ and $\norm{\sqrt u}_{H^1}$ are bounded, using $\min W>0$ and $\int Wu=1$. The cell function $W(y)(\cos y_i-m)$ has zero average in $y_i$ for every $y_{\ne i}$ and a bounded periodic primitive in that coordinate. Integration by parts against $uF$, for any fixed smooth $F(x)$, therefore yields
$\E_q[F(\cos(qx_i)-m)]=O(q^{-1})$. Expanding $\nabla f_j$ gives $M=mG+O(q^{-1})$ entrywise.

If $G$ had eigenvalues tending to zero along a subsequence, take corresponding unit vectors $t_q\to t$ and a further subsequence on which $\sqrt u$ converges strongly in $L^2$ and a.e. Then $u\to u_*$ in $L^1$ with $\int u_*\ge1/\max W$. The reciprocal test in Theorem~\ref{th:vector} and Poincar\'e's inequality bound the $L^2$ oscillation of $\log u$ about its Haar mean. The means are bounded above by Jensen. They cannot tend to $-\infty$, since on a set of uniformly positive measure $u$ exceeds a fixed positive constant by convergence in measure to $u_*$. Hence $\log u$ is bounded in $L^2$ on this subsequence. Fatou's lemma implies $u_*>0$ a.e. But then
\[
 \liminf t_q^{\mathsf T}Gt_q\ge\min W\int u_*
         \left|\sum_k t_k B_k\right|_A^2>0
\]
by independence and continuity of the fields. This is a contradiction.
\end{proof}
With baseline samples, the recovered $h$ gives
$\sigma_0=\E_\pi[h\cdot Ah+\dv(Ah)]$. Indeed $\int J\cdot\nabla\log\pi=0$ and $\sigma_0=\int J\cdot h$. Alternatively solve for the bare stationary law. The weak moment equations themselves are classical \cite{hansen}. Stationary interventional fitting, identifiability results for other intervention classes and local/global reconstruction are available \cite{lorch,zweig,lu}. The point of the present test functions is that the \emph{prescribed} grating forces rank for every fixed independent library. It gives no universal good pitch or condition number. If the chosen $M$ is already well conditioned at a coarser pitch, there is no population bias to remove by refinement.

For $N$ independent exact snapshots, matrix entries are averages of bounded $O(1)$ variables and right-hand entries of $O(q)$ variables. Hoeffding bounds for their finitely many entries and a union bound give the corresponding $O_p(N^{-1/2})$ and $O_p(qN^{-1/2})$ errors. When $\widehat M$ is invertible, multiplying the residual equation by its inverse bounds the coefficient error by $\norm{\widehat M^{-1}}(\norm{\widehat z-z}+\norm{\widehat M-M}\,|\theta|)$. In particular, if a simultaneous matrix error allowance is $\delta$ in operator norm and $s_{\min}(\widehat M)>\delta$, then $s_{\min}(M)\ge s_{\min}(\widehat M)-\delta>0$ on that confidence event. Good rank does not verify the family.

For a numerical example with angles $(x,y)$ set $d_1=e^{.47\sin x\cos y}$, $d_2=e^{-.33\cos x\sin y}$, $A_{ii}=d_i$, $A_{12}=(.28+.10\sin(x-y))\sqrt{d_1d_2}$. The features are coordinate tilts, $\nabla\cos(x-y)$, $(\cos y,0)$ and $(0,\sin x)$ with coefficients $(.34,-.22,.40,-.68,.56)$. Flux quadrature gives $\sigma_0=.47604142$. On a $169^2$ grid at $a=1$, $q=3,7,14$, the vector reconstruction errors relative to $\norm{c}_2$ were $.17507,.01299,.00334$. Its heat values were $.44593,.46723,.47376$. The five-feature population solution at $q=7$ recovered $.47604$ with matrix condition number $2.90$. Removing the fifth feature gave residuals below $3\times10^{-17}$ on the four training equations but residual $-.12449$ on the omitted test and heat $.32188$. With $10^5$ sampled configurations, 48 multinomial repeats and exact baseline moments, heat standard deviations on the 135-point grid per axis were $.0339,.0678$ at $q=3,7$. Agreement on a matched discretization is not independent physical validation. At $q=14$, a $101$ grid per axis had coefficient error $1.1\times10^{-4}$ despite a PDE residual near $3\times10^{-12}$.

\Needspace{9\baselineskip}
\subsection{The odd harmonic for diagonal diffusion}
\begin{proposition}\label{prop:diag}
If $A=\mathrm{diag}(d_i(x))$, set $b_i=c_i+\partial_i d_i$ and $\ell_i=\partial_i\log d_i$. Then
\[
 \sigma_0=\frac{q^2}{m}\E_q\sum_i d_i G_a(qx_i)
 -\frac{aq}{1-\kappa}\E_q\sum_i d_i\ell_i\sin(qx_i)+O(q^{-2}).
\]
The even term alone tends to $\sigma_0+\int J\cdot\ell$. If $\ell$ is a periodic gradient the latter integral vanishes.
\end{proposition}
\begin{proof}
In the lifted generator replace $L_0$ by $K=\sum_i d_i k_i$,
$k_i=\partial_{y_i}^2-a\sin y_i\partial_{y_i}$, and replace $L_1$ by
$M_1=\sum_i(2d_i\partial_{x_i y_i}+b_i\partial_{y_i}-ad_i\sin y_i\partial_{x_i})$.
Its fast invariant law remains $W$ at each $x$. The inverse of $K$ on centered smooth cell tests depends smoothly on $x$ by uniform ellipticity (differentiate the normalized Poisson equation successively). The same $\chi_i$ corrects slow tests and averaging gives $\kappa L$. The parity and slow estimates of Theorem~\ref{th:scalar} thus apply. With $t=\sin y$ and $r=\cos y+(a/2)\cos^2 y$, one has $k t=r'$ and $kr=G_a$. Testing $r_i$ and then $(b_i/d_i)t_i$ yields
\[
 q^2\E_q[d_iG_a]=\E_q M_1((b_i/d_i)t_i)+q^{-1}\E_q[L(b_i/d_i)t_i].
\]
Its limiting mean divided by $m$ is $\E_\pi[b_i^2/d_i+d_i\partial_i(b_i/d_i)]$, with error $O(q^{-2})$. Testing $F(x)\chi_i$ instead uses $K\chi_i=ad_i\sin y_i$ and $\overline{M_1(F\chi_i)}=(\kappa-1)(b_iF+d_i\partial_iF)$. Consequently
\[
 \frac{aq}{1-\kappa}\E_q[d_i F\sin(qx_i)]
 =\E_\pi[b_iF+d_i\partial_iF]+O(q^{-2})=\int FJ_i+O(q^{-2}).
\]
Take $F=\ell_i$. Subtracting the $i$th bare heat integrand $c_i^2/d_i+\partial_i c_i$ from the even integrand gives $b_i\ell_i+d_i\partial_i\ell_i$ identically.
\end{proof}
For $d_i=d_i(x_i)$ or $d_i=\alpha_i d(x)$ the correction vanishes in the limit. A general weight can require joint coordinates. For example take the diagonal entries of the previous numerical tensor, $\psi=\partial_1\ell_2-\partial_2\ell_1$, $c=.9(\partial_2\psi,-\partial_1\psi)$. The bare $\pi=1$. The missing circulation $.9\int\psi^2=.074205$ separates the true $.135647$ from the even limit $.209852$. On a $147^2$ grid at depth two and $q=5,7,10$ the corrected values are $.134900,.135340,.135516$.

Figure~\ref{fig:mobility} contrasts full-density drift reconstruction with the diagonal two-term power readout.

\begin{figure}[tbp]
\centering\includegraphics[width=\linewidth]{figures/02-variable-mobility.pdf}
\caption{Two distinct variable-mobility readouts. \textbf{A.} Relative $L^2$ error of the reconstructed current drift $c$ in the full-tensor example ($a=1$, $169^2$ grid). \textbf{B.} In the diagonal example ($a=2$, $147^2$ grid), open squares show the even term and filled circles show the odd-corrected score. Dashed lines mark the even limit $.209852$ and the bare heat $.135647$. These forward solves are numerical checks, not certified enclosures.}\label{fig:mobility}
\end{figure}

\section{Precision, weak response and an inertial obstruction}\label{sec:inertia}
The fast cell fluctuations of any nonconstant fixed smooth even channel $g$ remain order one while its centered contrast is $O(q^{-2})$ and can vanish. For example, applying the cell estimate to the squared centered sum gives limiting variance $n\,\overline{(g-\bar g)^2}>0$ under the product fast law. For the statistic in Theorem~\ref{th:scalar} this gives standard error of order $q^2/\sqrt N$ from $N$ independent configurations at fixed nonzero target and fixed dimension. To see how much choice of $g$ can help, normalize $\bar g=0$, put $k=\partial_y^2-a\sin y\,\partial_y$ and solve $k r=g$, $k t=r'$ in one cell, and choose $r$ even, $t$ odd. In dimensionless notation $h=b/D$, the two tests $r_i,h_i t_i$ as above give
\[
 q^2\E_q\sum_i g(qx_i)=\overline{t'}\,\sigma_0/D+O(q^{-2}).
\]
The coefficient uses $a\overline{\sin y\,t}=\overline{t'}$. It is also the quadratic coefficient under constant cell tilt $\eta$. Writing the perturbed density as $w(1+\eta h_1+\eta^2 h_2+\cdots)$, $w=e^{a\cos y}/I_0(a)$, the constant-flux equation gives $h'_1=1-e^{-a\cos y}/I_0(a)$ and $h'_2=h_1$, with $h_1$ odd and $\overline{h_2}=0$. Indeed the flux is $w(\eta H-H')$ for density $wH$. Periodicity fixes each flux coefficient, with the second zero by parity. Testing $r$ and then $t$ in the tilted cell gives $\langle g\rangle_\eta=-\eta\langle r'\rangle_\eta=\eta^2\langle t'\rangle_\eta$. Comparing coefficients gives $\overline{g h_2}=\overline{t'}$ and Cauchy--Schwarz minimizes $\sqrt{\overline{g^2}}/|\overline{g h_2}|$ at $g\propto h_2$. This optimizes leading independent-cell precision, not arbitrary experiments. At $q=8$, $a=1$ in the interacting example, the cell estimates are $8.9$ million configurations for $G_a$ and $3.4$ million for $h_2$ at $10\%$ one-standard-error precision. The $q^4$ cost persists. Moreover, fixed depth means peak applied force grows proportionally to $q$.

\paragraph{An independent weak probe.} Let $f=\sum_i e^{\ii qx_i}$ and let $\chi$ be the sum of the zero-depth static susceptibilities for potentials $-h\Re f,-h\Im f$ measured in their respective quadratures. For $R=(-L)^{-1}$ on centered functions and zero on constants, differentiated stationarity gives $\chi=D\Re\,\E_\pi[\nabla\bar f\cdot\nabla R f]$, where here $\bar f$ denotes complex conjugation. For each carrier the conjugated $-L$ is $Dq^2-\ii q(2D\partial_i+b_i)-L$. In $R e^{\ii qx_i}=e^{\ii qx_i}q^{-2}(a_0+q^{-1}a_1+q^{-2}a_2+\cdots)$ up to centering, matching powers gives
\[
 a_0=1/D,\quad a_1=\ii b_i/D^2,\quad
 a_2=-(2D\partial_i b_i+b_i^2)/D^3 .
\]
The leading coefficient is invertible, so a finite number of further smooth terms makes the residual arbitrarily high negative order. Centering, then applying the elliptic inverse to this residual controls its gradient in $L^2$. Smooth cross-coordinate Fourier averages are superalgebraically small by integration by parts. The diagonal order $q^{-2}$ term in $\chi$ includes the derivative of $a_1$ as well as $a_2$. It follows that $Dq^2(n-\chi)\to\sigma_0$. Replacing $n$ by the complex variance $\Var_\pi f=\E_\pi|f-\E_\pi f|^2$ changes the limit by zero and makes the equilibrium null exact at every pitch by the Gibbs response identity. The two-rotor example at $q=30$ gave $.75579$. Restriction to a subset gives a drift/divergence sum, not necessarily a nonnegative partial entropy rate.

\paragraph{Failure at fixed mass.}
For a free driven rotor $\tau\,\dd v_t=(v_*-v_t)\dd t+\sqrt{2D}\,\dd W_t$, $\dd X_t=v_t\dd t$, let $\Phi(t)=t-\tau(1-e^{-t/\tau})$. The displacement is Gaussian with mean $v_*t$ and variance $2D\Phi(t)$. Its linear change under a drift impulse has kernel $1-e^{-t/\tau}$. Summing the weak cosine and sine responses therefore gives
\[
 \chi=Dq^2\int_0^\infty \Phi'(t)e^{-Dq^2\Phi(t)}\cos(qv_*t)\dd t,\quad
 1-\chi=qv_*\int_0^\infty e^{-Dq^2\Phi(t)}\sin(qv_*t)\dd t .
\]
At zero mass the deficit times $Dq^2$ tends to $v_*^2/D$. At fixed positive $\tau$, put $s=qt$ and use $\Phi(t)\sim t^2/(2\tau)$ near zero, with a linear bound away from zero. The deficit itself tends to $v_*\int_0^\infty e^{-Ds^2/(2\tau)}\sin(v_*s)\dd s>0$ for $v_*\ne0$ (pair successive half-waves of the decreasing Gaussian). Thus the overdamped weak-probe calibration diverges at fixed positive mass and nonzero drive. This objection concerns the weak response, not all finite-depth kinetic protocols.

\paragraph{A distinct joint limit.} In the weak example with $\lambda=Dq^2\tau$ fixed the deficit coefficient relative to the overdamped value is $\int_0^\infty s\exp[-s+\lambda(1-e^{-s/\lambda})]\dd s$, by rescaling time by $Dq^2$ and expanding the sine. A separate finite-depth cell calculation is conditional. It changes the mass with $q$ and targets the limiting overdamped heat. For $\tau\,\dd v=(b-v-Daq\sin(qx))\dd t+\sqrt{2D}\,\dd W$ set $z=v/(Dq)$, $h=b/D$. Dividing the lifted generator by $Dq^2$ gives $K+q^{-1}M$, with
\[
 K=\sum_i\left(z_i\partial_{y_i}-\lambda^{-1}(z_i+a\sin y_i)\partial_{z_i}
             +\lambda^{-2}\partial^2_{z_i}\right),
 \qquad M=z\cdot\nabla_x+\lambda^{-1}h\cdot\nabla_z .
\]
Its cell equilibrium $\mu$ is $W$ times a centered Gaussian of covariance $\lambda^{-1}I$. Assume the centered cell Poisson solutions below and the derivatives used in the tests have polynomial growth, so that stationary cutoff tests apply (the forced Ornstein--Uhlenbeck representation bounds moments at fixed $\lambda$). Along any weak stationary subsequence, tests $H(x)g(y,z)$ with compactly supported velocity dependence give $\E[H Kg]=0$ in the limit. Disintegration and the uniqueness of the kinetic cell equilibrium identify its conditional law given $x$ as $\mu$. The uniform moments allow the polynomial-growth tests below by truncation. For $K\chi_i=-z_i$, the corrected slow test $f+q^{-1}\sum_i\chi_i\partial_i f$ yields the effective scalar $\mu[z_i\chi_i]=\mu[\partial_{z_i}\chi_i]/\lambda$ multiplying $\Delta+h\cdot\nabla$. This scalar is positive by the cell Dirichlet form. A velocity-independent solution would have nonperiodic derivative $-1$ in its angle. The slow invariant law is consequently $\pi$. For a single-coordinate $Kr=G_a$, $Kt=\partial_z r/\lambda$, parity makes the second source centered. Tests of $r$ and then $h_i t_i$ give $q^2\E_q\sum_iG_a\to C(a,\lambda)\sigma_0/D$, where $C=\mu[zt]=\mu[\partial_z t]/\lambda$. Applying these same tests with a constant tilt identifies $C$ as a one-cell quadratic response coefficient. At $a=2$ numerical values were $.69968,.71617,.82035,.88871$ at $\lambda=.01,.1,1,4$. These are not enclosures or a proof that $C$ never vanishes. No uniform growth or error estimates in $\lambda$ are supplied.

\section{Two finite pitches at positive mass}\label{sec:benchmark}
We now keep the mass fixed. On $\T^2$, in units with $D$, friction and thermal energy one, take $\tau=.005$, $V=-.7\cos(x_1-x_2)$, $U_q=-2\sum_i\cos(qx_i)$ and independent standard Brownian motions:
\[
 \dd x_i=v_i\dd t,\qquad \tau\,\dd v_i=(f-v_i-\partial_i(V+U_q))\dd t+\sqrt2\,\dd W_i.
\]
In the \emph{bare} model ($U_q=0$) the density proportional to
$\exp[-V-\tau\sum_i(v_i-f)^2/2]$ is invariant. In centered velocities the extra spatial transport $f(\partial_1+\partial_2)$ annihilates the position marginal. Stationary energy balance therefore gives mean supplied power $H_0=2f^2$. We use $f=1.5$ or $0$. They produce targets $4.5$ and $0$. In the measurement arm $U_q$ is imposed and the score is $S=(q^2/m)\sum_iG_2(qx_i)$, $m=I_1(2)/I_0(2)$. We neither subtract an equilibrium image nor use a fitted inertial correction.

\begin{proposition}\label{prop:finite}
Under the cap $2q\le8$ on the peak \emph{added} force per rotor, the continuum stationary means obey the enclosures below. The last column extrapolates previously reported driven-arm velocity-grid values; it is not an enclosure.
\begin{center}\small
\normalfont\begin{tabular}{cccc}\toprule
$q$& Driven mean & Equilibrium mean & Grid estimate\\\midrule
3 & $[4.24806392,4.24995620]$ & $[-.152412132168,-.152412132167]$ & $4.249010064$\\
4 & $[4.45543197,4.47172140]$ & $[-.023693210909,-.023693210908]$ & $4.463576668$\\\bottomrule
\end{tabular}
\end{center}
\end{proposition}
\begin{proof}[Computer-assisted proof and controls]
At equilibrium define $Z_l=\sum_{n\in\mathbb Z}I_{q|n|}(.7)I_{|n+l|}(2)I_{|n|}(2)$. Expanding the three Gibbs factors in angular Fourier series yields
$\E[\cos(lqx_i)]=Z_l/Z_0$. For $|n|\le8$ sum the positive defining Bessel series for $I_j(2r)=\sum_{s\ge0} r^{2s+j}/(s!(s+j)!)$ through $s=24$. The omitted series tail is at most its first omitted term divided by $1-r^2/((26)(26+j))$. The discarded $|n|>8$ total is at most $72(.35)^{9q}/(9q)!$ by $I_j(2r)\le e^{r^2}r^j/j!$ and a geometric majorant. Outward division by the positive $Z_0$ and use of $G_2$ give the equilibrium bounds.

For the driven enclosures put $y=\sqrt\tau(v-f)$ and $K=\tau L$, where $L$ is the physical-time generator. With $F=-\nabla(V+U_q)$, its exact action is
\begin{equation}
 K=(\tau f\mathbf1+\sqrt\tau\,y)\cdot\nabla_x+
       (\sqrt\tau F-y)\cdot\nabla_y+\Delta_y .\label{eq:stencil}
\end{equation}
A two-sided stationary OU representation writes $y_i=Z_i+\delta_i$, where the $Z_i$ are independent standard normals and $|\delta_i|\le c=\sqrt\tau(2q+.7)$. The shift may depend on $Z$, angles and past noise. For the normalized probabilists' Hermites $h_a=\mathrm{He}_a/\sqrt{a!}$ define
\[
 B_a=\sum_{j=0}^a \frac{\sqrt{a!/(a-j)!}}{j!}c^j .
\]
Translation of $h_a(Z_1+\delta_1)h_b(Z_2+\delta_2)$, boundedness of the shifts and the normal product norm give
$\norm{\exp(\ii k\cdot x)h_a h_b}_2\le B_aB_b$ by Minkowski. At equilibrium $B_a=1$ suffices for this bound. In particular a finite real test $\phi$ with
\begin{equation}
 S-C=K\phi+r,\quad
 \rho=\sum_{k,a,b}(|\Re r_{kab}|+|\Im r_{kab}|)B_aB_b
       \quad\Longrightarrow\quad |\E S-C|\le\norm r_2\le\rho .\label{eq:witness}
\end{equation}
No exact conjugate symmetry of the rounded complex arrays is needed. For this real target take the real part of the proposed test and residual. The operator $K$ commutes with real parts and the displayed norm bound can only decrease. Velocity cutoff is justified by all polynomial moments. Generator stationarity, not proximity of an approximate invariant density, gives the conclusion.

For reproducibility, the finite basis in each solve has $|k_i|\le K_x$, $k_1+k_2=0\bmod q$, and Hermite indices $0,\dots,H-1$ in each coordinate. Approximate dual solutions are rounded in both quadratures to multiples of $2^{-38}$. The constant coefficient is recorded as a centering scalar and removed from $\phi$. For every rounded coefficient, apply \eqref{eq:stencil} with
$\partial h_a=\sqrt a\,h_{a-1}$ and $y h_a=\sqrt{a+1}\,h_{a+1}+\sqrt a\,h_{a-1}$. The force shifts are $\pm qe_1,\pm qe_2,\pm(e_1-e_2)$ with signed sine amplitudes. Include neighbors \emph{outside} the finite basis. Coefficients $\sqrt{a/200}$ are enclosed by adjacent multiples of $10^{-12}$ using integer square roots. The factor $q^2/m$ is bracketed with 21 positive Bessel terms and twice the first omitted term. Replacing each root by its lower endpoint costs at most
\[
 10^{-12}(4K_x+4q+7/5)\max_{0\le a\le H}B_a^2
       \sum|\phi_{kab}|_1
\]
using $|z|_1=|\Re z|+|\Im z|$ and an upper rounding of $B_a$. Sum rational coefficient residuals, this stencil error and ten times the error in $q^2/m$. At $(K_x,H)=(30,14)$ for $q=3$ the center is $1167958992445/274877906944$ and radius at most $.00094614$. For $q=4$, $(36,15)$ gives center $613469308343/137438953472$ and radius $.02711929$. Increasing to $(40,16)$ gives center $4.4635766851$ (rounded) and radius $.00814472$ as used in the table.
\end{proof}

A distinct velocity-jump approximation takes standardized uncentered velocities on $[-L,L]$ with reflecting endpoints, grid spacing $h$, discrete equilibrium weights $\pi_j\propto e^{-y_j^2/2}$, and neighbor rates
$h^{-2}\sqrt{\pi_{j\pm1}/\pi_j}(1\pm h\sqrt\tau(f+F_i)/2)$ in $\tau$-rescaled time. The recorded $q=4$ calculation with $L=8$ and eight velocity modes reports $4.5312434,4.4804942,4.4678061,4.4646340$ at $h=.1,.05,.025,.0125$. At each pitch the table extrapolates the two finest reported estimates $S_h,S_{h/2}$ as $(4S_{h/2}-S_h)/3$. The underlying grid solve is not archived. The same record gives provisional finite-mass estimates $2.78173,3.77605$ at $q=1,2$, outside the $.45$ tolerance, and overdamped comparisons $4.19222,4.36511$ at $q=3,4$. Neither comparison has archived solver output. They suggest that inertia offsets some coarse-pitch bias here; none is used in a certificate.

\paragraph{Independent configurations with calibrated optics.}
For a wrapped Gaussian point spread function of standard deviation $.06$ rad, take $T_l=\exp[-l^2(.06)^2/2]$, invert each nominal transfer, and assume the actual-to-nominal transfer ratios differ from one by at most $10^{-4}$ with correct phase. Use $N=5\times10^6$ independent stationary two-angle draws per condition. The equivalent observation is a registered pair of noisy angles per draw with the specified marginal transfers. Within-pair independence is not needed. The single-draw score has range at most $2A_q(3/T_{2q}+1/T_{3q})$ with $A_q=2q^2/m$. For up to eight predetermined readings a union-Hoeffding half-width is therefore $A_q(3/T_{2q}+1/T_{3q})(2\log(16/.05)/N)^{1/2}$. The transfer bias is at most $4A_q10^{-4}$. At $q=3,4$ the two statistical widths are $.170758,.324773$ and transfer allowances $.010319,.018345$ (rounded up). Even with the coarser $(36,15)$ driven enclosure for $q=4$, the total absolute errors about $4.5$ are at most $.433012,.406660$ using unrounded quantities. The corresponding bounds about zero are $.333489,.366810$. This compares only the four named means under a conservative simultaneous allowance. No independent-frame assumption will be used in the following trajectory calculation.

\section{One stationary trajectory per optical exposure}\label{sec:optical}
A photon in an image supplies a position in the plane, not an angle exactly on a known ring. Let $R$ be a registered radius, $\theta$ the grating-referenced angle and $u=\log(r/R)$ the emitter's radial displacement in logarithmic units. Assume pathwise $|u|\le\varepsilon$. Consider a single angular frequency $l>0$.
\Needspace{7\baselineskip}
\begin{lemma}\label{lem:optical}
Among smooth single-mode rotation-covariant weights whose values are invariant under every sufficiently small emitter-centered circular blur in an open annulus, the least uniform absolute error in approximating $\cos(l\theta)$ over $|u|\le\varepsilon$ is
\[
 e_l=\tanh^2(l\varepsilon/2),\qquad
 w_l=d_l\cosh(lu)\cos(l\theta),\qquad
 d_l=\frac{2}{1+\cosh(l\varepsilon)} .
\]
\end{lemma}
\begin{proof}
Small circle averaging gives $w+\delta^2\Delta w/4+o(\delta^2)$, hence $\Delta w=0$ on the band. Conversely harmonic weights reproduce their center under every mixture of such circles whose filled disks lie in their harmonic domain. The radial equation for either quadrature in $u$ has basis $\cosh(lu),\sinh(lu)$. Averaging over $\theta\mapsto-\theta$ and $u\mapsto-u$ cannot increase the supremum error and leaves only the cosine times $\cosh$. The endpoint errors for coefficient $d$ are $|d-1|,|d\cosh(l\varepsilon)-1|$. Equating them on opposite sides of one gives the stated result with equality at $\theta=0$. If exact unit trace and zero radial derivative at the central circle are instead imposed, $d=1$ and the worst error is $\cosh(l\varepsilon)-1$.
\end{proof}
This optimum concerns one universally invariant mode, not the best possible nonlinear reconstruction from a specified image distribution. Now let at least $1-p$ of the conditional kernel be circular about the emitter, supported in a disk of radius $sR$, $s<e^{-\varepsilon}$. The remaining halo is arbitrary. On the closed detector annulus $r/R\in[e^{-\varepsilon}-s,e^\varepsilon+s]$ use $w_l$ and assign zero weight outside. Count \emph{all} photons in the normalization. Set
\[
 B=\max(-\log(e^{-\varepsilon}-s),\log(e^\varepsilon+s)),\quad
 M_l=d_l\cosh(lB),\qquad K_l=d_l\cosh(l\varepsilon).
\]
Core disks never contain the origin and lie in the annulus. The analytic continuation of $w_l$ is harmonic there, so the core mean is the emitter value even at a touching boundary. Replacing that mean by a halo costs at most $p(M_l+K_l)$. The difference from $\cos(l\theta)$ is at most $e_l+p(M_l+K_l)=:b_l$. A bound on the mass outside the disk alone does not establish the isotropy of its core.

For each fixed-count exposure of duration $T$ suppose that, conditional on the molecular path and exogenous kernel history, $n_\gamma$ independent marks choose uniform exposure times, equiprobable rotors and their corresponding conditional kernels. Counts are fixed by the sampling model. If one conditions on random counts, the joint conditioning must preserve each specified stationary path law and the conditional mark model. For example, independent homogeneous Poisson clocks independent of all molecular paths and kernels have this property. The kernel can otherwise vary with emitter and time. The estimator is $A_q(1-\overline F)$ with $F=3w_{2q}+w_{3q}$, the bar now denoting a photon sample average. Its pathwise systematic deviation from the true path mean of $S$, before shot noise, is at most $b_q^*=A_q(3b_{2q}+b_{3q})$. For $z=\cos(q\theta)$ the two angular factors are $2z^2-1$ and $4z^3-3z$. Using $|4z^3-3z|\le3|z|$ and completing the square bounds $F$ below by $-3M_{2q}-3M_{3q}^2/(8d_{2q})$ and above by $3M_{2q}+M_{3q}$. Thus the half-range
\[
 h=3M_{2q}+\tfrac12(M_{3q}+3M_{3q}^2/(8d_{2q}))
\]
bounds each mark's standard deviation. Centered shot noise $N$ has conditional mean zero and mean square at most $W_\gamma^2=(A_q h)^2/n_\gamma$.

\paragraph{Path fluctuations without an independence ansatz.}
For a rounded first witness \eqref{eq:witness}, remove its additive constant and let $\norm{\phi}_2\le V_\phi$. Set $E_\phi=\E|\nabla_y\phi|^2$. The identity $\E K(\phi^2)=0$ gives $E_\phi=-\E[\phi K\phi]=\E[g]+\E[\phi r]$, where $g=-\phi(S-C)$. Verify a second finite test $g-c_2=K\psi+s_2$ with $\norm{s_2}_2\le\rho_2$. Then
\begin{equation}
 c_2-\rho_2-V_\phi\rho\le E_\phi\le c_2+\rho_2+V_\phi\rho . \label{eq:energy}
\end{equation}
This seeks only the stationary energy of the \emph{finite} first witness. The stationary second-moment bound used the products of normalized Hermites, not an assumption that the unknown invariant kinetic density is Gaussian. For the second target the projection to real parts also commutes with multiplication by the real $C-S$. Thus both bounds pertain to the same real first witness, even if obtained using complex arithmetic. To compute the coefficients, convolve the first rounded coefficients exactly with the angular coefficients of $C-S$ using a dyadic approximation to $q^2/m$. Include modes outside the second solve, allow half a lattice unit for each rounded target entry with its Hermite weight, and add $10V_\phi$ times the error in the Bessel factor. Apply the previous full residual test to the result. Table~\ref{tab:witness} gives the numerical parameters. Spectral Langevin Poisson approximation has a general theory \cite{roussel}. Here verification uses the explicit residual rather than invoking convergence at the chosen cutoff.

\begin{table}[ht]
\centering\small
\begin{tabular}{ccccrrrr}\toprule
$q,f$ & first $(K_x,H)$ & second $(K_x,H)$ & $\rho\le$ & $V_\phi\le$ & $c_2$ & $\rho_2\le$ & $[E_-,E_+]$\\\midrule
$3,1.5$ &$30,14$&$36,16$&.00094614&3313&13786.148&.171011&$[13782,13790]$\\
$3,0$ &$30,14$&$36,16$&.00067340&4697&13389.500&.063705&$[13386,13393]$\\
$4,1.5$ &$40,16$&$44,17$&.00814472&4281&25028.343&4.938302&$[24988,25069]$\\
$4,0$ &$36,15$&$40,16$&.00903445&4262&24012.935&3.989080&$[23970,24056]$\\\bottomrule
\end{tabular}
\caption{Finite witness bounds for \eqref{eq:energy}. Centers are displayed to three decimals. Endpoints use dyadic centers.}\label{tab:witness}
\end{table}

It\^o's formula for $U=T^{-1}\int_0^T S\,\dd t-C$ gives a stationary endpoint $\tau(\phi_T-\phi_0)/T$, a martingale with norm $\sqrt{2\tau E_\phi/T}$ and the averaged residual. Signs do not affect the following two estimates:
\[
 \norm U_2\le m_T:=\rho+2\tau V_\phi/T+\sqrt{2\tau E_+/T},\quad
 \sd(U)\ge \max\{0,\sqrt{2\tau E_-/T}-2\tau V_\phi/T-\rho\}.
\]
For the second inequality center the residual, which does not increase its norm, then use the reverse triangle inequality. For $q=3,f=1.5$ $\sd(U)\ge.8417$ at $T=100$. At $T=5\times10^5$ the standard deviation lies in $[.01559,.01762]$ (endpoints rounded outward). This is not a lower bound for a confidence quantile or a necessary exposure duration.

\begin{theorem}\label{th:movie}
For the four stationary arms of Proposition~\ref{prop:finite}, take $\varepsilon=.004$, $s=.10$, $p=10^{-4}$, and, in \emph{each} exposure, $T=5\times10^5$ and $n_\gamma=2\times10^8$. Under the optical and conditional sampling assumptions above, all four photon estimates are within $.45$ of their respective bare powers with joint probability at least $.95077$.
\end{theorem}
\begin{proof}
$U$ is path-measurable and $\E[N\mid\text{path, kernels}]=0$, so $\E[(U+N)^2]\le m_T^2+W_\gamma^2$ without independent molecular frames. Deducting the pathwise bias and the known $|C-H_0|$ leaves $d=.45-b_q^*-|C-H_0|>0$. A failed gate implies $|U+N|>d$. The second-moment inequality gives the final column below:
\begin{center}\small
\begin{tabular}{crrrrr}\toprule
$q,f$ & $b_q^*\le$ & $W_\gamma\le$ & $m_T\le$ & $d\ge$ & failure $\le$\\\midrule
$3,1.5$&.043243&.008897&.017620&.155767&.016057\\
$3,0$  &.043243&.008897&.017134&.254345&.005762\\
$4,1.5$&.108555&.019402&.030622&.305022&.014125\\
$4,0$  &.108555&.019402&.031055&.317752&.013280\\\bottomrule
\end{tabular}
\end{center}
The four upper bounds sum to $.049224$. The unrounded interval sum is below $.049222405$. No independence between exposures is required.
\end{proof}
Figure~\ref{fig:budgets} separates the deterministic allowances from the probability bounds.

\begin{figure}[tbp]
\centering\includegraphics[width=\linewidth]{figures/03-exposure-budget.pdf}
\caption{How the four exposures meet their absolute-error gates. \textbf{A.} In each $.45$ bar, $|C-H_0|$ measures the mismatch of the first witness center to the bare target. Subtracting this and the optical systematic allowance leaves the open segment for path and photon fluctuations. \textbf{B.} Conditional on the stated experimental assumptions, the upper bounds on the four failure probabilities sum to less than $4.923\%$. These are not observed failure rates. No independence between arms is used.}\label{fig:budgets}
\end{figure}

Exact stationarity at the start of each exposure is assumed, not obtained from a certified burn-in. The fixed-count theorem does not bound the probability of obtaining that count by a deadline. Equal brightness, continuous or corrected positions, full counts, relative phase, center and radius must be controlled. For example a uniform angular population of brightness $1+\beta\cos(2q\theta)$ gives the same image as that modulated population at uniform brightness. At $q=4,\beta=.01$ the ideal two-rotor discrepancy is $3q^2\beta/m\simeq.688$. A radial standard deviation is not a pointwise support guarantee, and axis symmetry of a camera need not imply emitter-centered isotropy. At $\varepsilon=.01$, even the $q=4$ no-halo allowance is about $.38460$. More photons do not remove systematic error or trajectory variance.

For scale only, the $R=20\,\mu\mathrm m$, $D=.1295\,\mu\mathrm m^2/\mathrm s$ colloidal ring of Cereceda-L\'opez et al.\ \cite[Table~1]{colloid} gives $R^2/D\simeq3089\,\mathrm s$ per angular diffusion unit. Under this conversion a \emph{sufficient}, not necessary, $5\times10^5$ units is about 49 years per exposure, and $\tau=.005$ would mean $15.44\,\mathrm s$. The reference experiment does not realize this proved combination of relaxation time, coupling, bath, support and photon normalization. The target tested is known common-drive power rather than an independently measured hidden heat source.

\paragraph{An alternative for common blur.} At exact radius $R$ with one centered radial point spread function shared by all emitters and times, let $t=kR$, $X_l=J_l(kr)\cos(l\theta)$, $Y=J_0(kr)$, with $J_l$ the ordinary Bessel function. Angular integration of the plane-wave expansion gives conditional expectations $H(k)J_l(t)\mu_l$ and $H(k)J_0(t)$, where $H$ is the common radial transfer and $\mu_l$ the true path harmonic. This follows by expanding a plane wave along all directions, multiplying its Fourier transform by $H(k)$ and taking its $l$th and zeroth angular coefficients. For prechosen nonzero Bessel factors and $\bar Y\ne0$, the estimate $(J_0(t)/J_l(t))\bar X_l/\bar Y$ has error at most $(1+|J_0(t)/J_l(t)|)\delta/|\bar Y|$ whenever both sample means are within $\delta$ of expectation. The two sample-mean bounds hold together with probability at least $1-4e^{-n_\gamma\delta^2/2}$ conditional on the path, by boundedness. This is not a coverage claim conditional on passing a denominator threshold. For a log-radius band add $|J_0/J_l|\sup_{|u|\le\varepsilon}|J_l(te^u)-J_l(t)|+\sup_{|u|\le\varepsilon}|J_0(te^u)-J_0(t)|$ to the numerator. An unresolved denominator or transfer zero calls for abstention. This is a specialization of Fourier blur-invariant quotients \cite[Theorem~3]{flusser}, not an unbiased ratio or a component of Theorem~\ref{th:movie}.

\section{Positive mass and a fixed longitudinal potential}\label{sec:shear}
The next experiment uses a different kinetic system. Friction and thermal energy are again one. For known $\tau>0$ and known smooth nonconstant periodic $V$, write $A=V'$ (a scalar force profile, not the tensor of Section~\ref{sec:tensor}). With independent thermal noises set
\begin{align}
 \dd X=v\dd t,\quad &\tau\dd v=(-v-A(X)+u(Y))\dd t+\sqrt2\,\dd B, \nonumber\\
 \dd Y=w\dd t,\quad &\tau\dd w=-w\dd t+\sqrt2\,\dd W .\label{eq:shear}
\end{align}
The unknown external shear is real, with no constant term,
$u(y)=\sum_{k=1}^K(c_ke^{\ii ky}+\bar c_ke^{-\ii ky})$, and $|c|^2=\sum_{k=1}^K|c_k|^2$. A stationary \emph{paired} positions experiment gives the complex vector
$M_k(c)=\E[A(X)e^{-\ii kY}]$. It does not give this vector from two unpaired histograms. In particular, transverse translation changes the shear phases without changing either marginal. Define
\[
 F_k(t)=e^{-k^2\Phi(t)},\qquad
 p_k=\tau^{-1}\int_0^\infty e^{-t/\tau}F_k(t)\dd t,\qquad
 \Phi(t)=t-\tau(1-e^{-t/\tau})\quad(t\ge0).
\]
Removing $V$ for the target experiment gives exactly
\begin{equation}
 P_0(c)=\E[u(Y)v]=2\sum_{k=1}^K p_k|c_k|^2 .\label{eq:shearheat}
\end{equation}
Indeed the bare velocity is an independent centered thermal OU component plus the causal convolution of $u(Y)$ with the friction kernel. The uniform initial transverse angle selects opposite Fourier modes in the shear autocorrelation and the transverse displacement has variance $2\Phi(t)$. In stationary energy balance the external work is heat into the two \emph{fixed} baths. The bare joint positions are uniform by longitudinal translation invariance and free transverse motion even when this power is positive. We do not model an ambient moving solvent.

Harmonically trapped particles in shear already exhibit signed positional cross-correlations at positive inertia \cite{rzehak,holzer}. Static density changes under nonconservative optical forcing and exact shear filtering for inertial transport are also known \cite{mangeat,boi}. Here $V$ is any nonconstant periodic profile and the force contains arbitrarily chosen, but finitely many, unknown Fourier quadratures. The problem is whether any of them can have zero gain in a single fixed measurement pattern.

\begin{theorem}\label{th:shear}
At fixed $V,\tau,K$ the map $c\mapsto M(c)$ is real analytic near zero. Its real derivative acts by the same positive scalar $J_k$ on the two quadratures of each mode. With equilibrium averages $R_0=\E[A^2]>0$ and $R_1=\E[(V'')^2]$ and $a_k=k^2\tau$,
\begin{equation}
 J_k\ge j_k:=
 \frac{\tau R_0 a_k}{(1+a_k)(2+a_k)(1+a_k+\tau R_1/R_0)}>0 .\label{eq:j}
\end{equation}
In fact $k^2J_k\to R_0$ and $|k|p_k\to\sqrt{\pi/(2\tau)}$. A sufficiently small finite-band shear and its \emph{bare} power are therefore identified by $M$. An explicit sufficient neighborhood is given below.
\end{theorem}
\begin{proof}
At zero shear the longitudinal subsystem is Gibbs for $V$ and the transverse subsystem is free and stationary. For a perturbing force $f(Y)$, integration of $(f/\tau)\partial_v$ against the equilibrium velocity Gaussian gives the observable $vf$. The stationary linear response formula gives the integral of its correlation with $A(X_t)e^{-\ii kY_t}$. The needed regularity follows from the periodic kinetic resolvent expansion \cite[Prop.~3 and \S5.2]{jps}, made quantitative in Proposition~\ref{prop:radius} below. The coefficients and perturbation in \eqref{eq:shear} are smooth, bounded in position, with full velocity noise, periodic positions and strictly positive finite friction and mass. These are the autonomous, compact-position case of that theory. Its Proposition 3 supplies the local perturbative expansion, not the positive gain or the explicit force radius below. The uniform transverse initial angle selects $f_k=(2\pi)^{-1}\int_0^{2\pi}f(y)e^{-\ii ky}\,\dd y$. Thus $f_k=c_k$ for $f=u$; there is no factor of two. The two subsystems are independent at equilibrium, whence
\[
 J_k=\int_0^\infty C(t)F_k(t)\dd t,\qquad
 C(t)=\E[v_0 A(X_t)],\qquad R(t)=\E[A(X_0)A(X_t)].
\]
Momentum reversal yields $C(t)=-\E[A(X_0)v_t]$. The velocity equation then gives $\tau C'=-C+R$, $C(0)=0$. It is important that $R$ need not be nonnegative at each time.

Write the even stationary autocorrelations $R(s),F_k(|s|)$ as Fourier transforms $\int e^{\ii\omega s}\dd\mu(\omega)$, $\int e^{\ii\eta s}\dd\nu(\eta)$ of even nonnegative measures of masses $R_0,1$. The latter is the autocorrelation of $e^{\ii kY_t}$. Mean-square differentiation of the two underlying signals at zero shows their spectral second moments are $R_1/\tau,k^2/\tau$, respectively. Their time derivatives are $vA'(X)$ and $\ii kw e^{\ii kY}$. Solving the equation for $C$ moves its kernel onto $F_k$:
\[
 J_k=\tau^{-1}\int_0^\infty e^{-p/\tau}\int_0^\infty R(s)F_k(s+p)\dd s\,\dd p .
\]
The shifted even kernel has the exact expansion
\[
 F_k(|s|+p)=e^{-k^2p}F_k(|s|)\sum_{n=0}^\infty
 \frac{[a_k(1-e^{-p/\tau})]^n}{n!}\,e^{-n|s|/\tau}.
\]
Every term has nonnegative integral against $R$ on the half-line. For $n\ge1$ the inner spectral factor after the $s$ integral is $(n/\tau)/[(n/\tau)^2+(\omega+\eta)^2]$. For $n=0$ use that the integrable positive-definite $F_k(|s|)$ has a nonnegative Fourier transform and integrate it against $\mu$. Absolute interchange of the full series follows from bounded $R$ and integrability of $F_k$ at $k\ne0$. Retaining $n=1$, integrating over $p$ and applying Jensen to $x\mapsto(1+x)^{-1}$ under $(\mu/R_0)\otimes\nu$ yields
\[
 J_k\ge\frac{a_k}{(1+a_k)(2+a_k)}
 \iint\frac{\tau\,\dd\mu\,\dd\nu}{1+\tau^2(\omega+\eta)^2}\ \ge\ j_k .
\]
The mixed frequency expectation vanishes by evenness. This proves strict positivity without convexity of $V$.

Near zero $C(t)=R_0t/\tau+o(t)$ and $\Phi(t)=t^2/(2\tau)+O(t^3)$. Split the integral at a small fixed $\delta>0$. Above $\delta$, convexity gives $\Phi(t)\ge\Phi(\delta)+\Phi'(\delta)(t-\delta)$, an exponentially small tail. Below it $\Phi(t)\ge ct^2$ and $|C(t)|\le R_0 t/\tau$ by the ODE. Substituting $t=s/|k|$ and using Gaussian domination proves both limits. Positivity of the finitely many remaining multipliers proves the local inverse assertion by finite-dimensional inverse function theory once analyticity is established.
\end{proof}
Thus the tangent map on mean-zero profiles is an isomorphism between the mean-zero Sobolev spaces $H^s_0\to H^{s+2}_0$ for every real $s$ (subscript zero here means zero mean). Its inverse loses two derivatives. The quadratic heat form in linearized data has weights $p_k/J_k^2\asymp |k|^3$. Neither fact proves a nonlinear inverse on an infinite-dimensional ball. For an even $V$, $(X,v)\mapsto(-X,-v)$ changes $c\mapsto-c$ and flips $A$, so $M$ is odd. The error in inserting $M_k/J_k$ for $c_k$ in \eqref{eq:shearheat} is then $O(|c|^4)$ at fixed $K$.

\begin{proposition}\label{prop:radius}
Set $\lambda=e^{-\osc V}$, $\kappa_-= \max(0,-\inf V'')$ and define
\[
 \alpha=\sqrt{\tau/\lambda},\qquad
 \beta=\sqrt\tau\,[1+\sqrt{2(1+\kappa_-/\lambda)}]+1/\sqrt\lambda,\qquad
 C_*=\left(\frac{\beta+\sqrt{\beta^2+4\alpha}}2\right)^2 .
\]
Let $G=2\sqrt{KC_*}$, $j=\min_{1\le k\le K}j_k$. On $|c|\le r_*$, where
\[
 r_*=\frac{1-(1+j/(2\sqrt{R_0}G))^{-1/2}}G,
\]
$|M(c)-M(d)|\ge(j/2)|c-d|$ for all $c,d$ in the ball. The image contains $|y|<jr_*/2$ and the local inverse is analytic in the interior.
\end{proposition}
\begin{proof}
All norms in this proof are equilibrium $L^2$. Write positions as $Q=(X,Y)$, standardized velocities as $r=\sqrt\tau(v,w)$. The equilibrium generator is $L=T/\sqrt\tau+S/\tau$ with $T=r\cdot\nabla_Q-\nabla V\cdot\nabla_r$ skew-adjoint and $S=\Delta_r-r\cdot\nabla_r$ symmetric. For centered $g$ put $h=Lg$, $n=\E_r g$, $m=g-n$. Gaussian Poincar\'e and dissipativity give $\norm m\le\norm{\nabla_r g}\le\sqrt{\tau\norm g\norm h}$. On positions solve $(-\Delta_Q+\nabla V\cdot\nabla_Q)\psi=n$. Comparing the position Gibbs weight with Haar gives Poincar\'e gap $\lambda$, so $\norm{\nabla\psi}\le\norm n/\sqrt\lambda$. Integration by parts twice yields the weighted Bochner identity
$\norm n^2=\norm{D^2\psi}^2+\int\nabla\psi^{\mathsf T}D^2V\nabla\psi\,\dd\pi$, hence $\norm{D^2\psi}^2\le(1+\kappa_-/\lambda)\norm n^2$.
Testing $h$ against $\xi=r\cdot\nabla\psi$ uses $S\xi=-\xi$ and
\[
 T\xi=-n+(r\otimes r-I):D^2\psi .
\]
The centered Gaussian quadratic has norm $\sqrt2\norm{D^2\psi}$. Moving $T,S$ onto $\xi$, isolating the $n$ term and dividing by $\norm n$ gives
\[
 \norm n\le\sqrt{\tau/\lambda}\norm h+
       (\sqrt{2(1+\kappa_-/\lambda)}+1/\sqrt{\tau\lambda})\norm m .
\]
The zero-$n$ case is immediate. Adding $\norm m$ and solving the scalar quadratic gives $\norm g\le C_*\norm h$. The core estimate extends to the closed mean-zero inverse of $L$, whose existence on the periodic equilibrium Langevin space follows from \cite[\S5.2, Lemmas 5--7]{jps} (use the zero time-Fourier mode).

For $B_c=(u/\sqrt\tau)\partial_{r_x}$ the same dissipation estimate implies
$\norm{B_cL^{-1}\Pi}\le\sqrt{C_*}\norm u_\infty\le G|c|$ with $\Pi$ the equilibrium centering projection. Write $T_c=(-B_c L^{-1}\Pi)^*$. It has mean-zero range. For $G|c|<1$ the convergent series $\sum_{n\ge0}T_c^n1$ has mass one and is the stationary density relative to equilibrium. To detail the identification, its fixed-point equation tested on $Lg$ gives precisely $\int(L+B_c)g\,\dd\nu=0$ on the smooth generator core. This $L^2$ density has finite total variation and polynomial velocity moments by Gaussian Cauchy--Schwarz. Here is the passage from weak stationarity to invariance on the whole norm ball. For a smooth compactly velocity-supported test $f$, let $P_t^c f$ be its evolution under the perturbed Markov semigroup. On each bounded time interval the first and second spatial and velocity derivatives of $P_t^c f$ are bounded. Indeed the additive-noise stochastic flow has first and second variational equations with bounded drift derivatives, giving pathwise bounds by Gronwall's inequality. Multiplying $P_t^c f$ by a smooth velocity cutoff and removing it is justified by these bounds, the at-most-linear drift and the finite moments of $|\nu|$. The weak equation thus gives $\frac{d}{dt}\int P_t^c f\,\dd\nu=\int(L+B_c)P_t^c f\,\dd\nu=0$. This proves invariance. The mixing conclusion in \cite[Prop.~1]{jps}, applied to bounded tests and integrated against $\nu$ by domination, identifies the mass-one signed invariant with the stationary probability. This is the Neumann argument of that reference with the displayed norm bound. It gives joint real analyticity because $B_c$ depends real-linearly on the coefficients. At zero, differentiating the series or integrating the centered equilibrium semigroup gives the response formula used above.

The functions $A(X)e^{\ii kY}$ are orthogonal with squared norm $R_0$. Data extraction therefore has operator norm $\le\sqrt{R_0}$ by Bessel's inequality. On $|c|\le r<1/G$, differentiating terms of degree at least two now yields
\[
 \norm{DM(c)-DM(0)}\le\sqrt{R_0}G\big[(1-Gr)^{-2}-1\big].
\]
At $r_*$ this is $\le j/2$. Subtract the linear map along the segment $[c,d]$ to obtain the asserted lower Lipschitz bound. For $|y|<jr_*/2$, the map
$c\mapsto DM(0)^{-1}(y-M(c)+DM(0)c)$ maps the closed force ball into itself and has Lipschitz constant at most $1/2$. Its fixed point supplies the asserted data ball.
\end{proof}
For example, $V=-\cos X/2$, $\tau=1/16$, $K=2$ give $\lambda\ge1/3$, $\kappa_-\le1/2$, $1/24\le R_0\le1/4$, $R_1\le1/4$. The lower bound on $R_0$ follows by comparing the Gibbs weight to uniform and using $\int\sin^2 X=1/2$. These bounds give $C_*<16$, $G<12$, $j>1/30000$ (insert $k=1,2$ separately in \eqref{eq:j}). The derivative remainder at $r=10^{-7}$ is $<1/60000$. This ball covers $|y|<10^{-7}/60000$. It is a sufficient radius, not a measured size of the chart or evidence that a particular drive lies inside it.

\begin{theorem}\label{th:hidden}
Allow an additional unknown Fourier coefficient $z$ at any fixed $m>K$ but observe only $M_1,\ldots,M_K$. At every sufficiently small data vector $y$, including nonzero vectors, exact bare heat is no longer identified. For all small $z\ne0$ one can realize the same $y$ at hidden coefficients $0,z,-z$ with at least two heats separated by $p_m|z|^2$.
\end{theorem}
\begin{proof}
A pure hidden mode has exact $Y\mapsto Y+2\pi/m$ symmetry, hence $M_1=\cdots=M_K=0$ even though $P_0>0$. For general small data use analyticity with $K+1$ selected frequencies, and $D_c M(0,0)=\mathrm{diag}(J_k)$, $D_z M(0,0)=0$ by the same Fourier selection. The real analytic implicit function theorem gives $c=g(y,z)$, $g(0,0)=0$, $D_zg(0,0)=0$, so that $M(g(y,z),z)=y$. The power on this chart is exactly
\[
 Q(y,z)=2\sum_{k\le K} p_k|g_k(y,z)|^2+2p_m|z|^2 .
\]
In real coordinates $D_z^2Q(0,0)=4p_m I_2$, hence by continuity $D_z^2Q\ge2p_m I_2$ on a product neighborhood. Integration on the segment from $-z$ to $z$ yields
$[Q(y,z)+Q(y,-z)]/2-Q(y,0)\ge p_m|z|^2$. At least one of the two alternatives has the stated separation. Uniformity in $m$ and ambiguity from the \emph{full} joint density do not follow.
\end{proof}

\paragraph{Nonlinear check at known inputs.} For the preceding $V,\tau,K$ use
$c_1=(4-2\ii)/16$, $c_2=(2+3\ii)/16$ and separately one half of both. The position moments have the following outward enclosures.
\begin{center}\small
\begin{tabular}{ccll}\toprule
amplitude & $k$ & $\Re M_k$ & $\Im M_k$\\\midrule
half&1&$[.0075483592,.0075509258]$&$[-.0037766132,-.0037740466]$\\
half&2&$[.0015147721,.0015181951]$&$[.0022732662,.0022766892]$\\
full&1&$[.0137791543,.0137892866]$&$[-.0069108052,-.0069006729]$\\
full&2&$[.0027557060,.0027659572]$&$[.0041428884,.0041531397]$\\\bottomrule
\end{tabular}
\end{center}
For instance $2\Re M_1(\mathrm{half})-\Re M_1(\mathrm{full})>.00130$. These forward checks are \emph{outside} the displayed sufficient force radius and certify no inverse at those amplitudes. The finite backward Poisson tests for $\tau L$ use angular frequencies $|k_x|\le7$, $|k_y|\le10$ and unnormalized probabilists' Hermites of total degree at most 13. Round both quadratures to dyadics. Applying the untruncated generator stencil to these polynomials gives exact residual coefficients for the trigonometric forces and rational $\sqrt\tau=1/4$ used here. In stationary standardized velocities $r_x=Z+\delta$, $r_y=W$ with independent standard normals $Z,W$ and $|\delta|\le b=\sqrt\tau(\norm A_\infty+\norm u_\infty)$. Translation and Cauchy--Schwarz bound the expectation of an angular carrier times $\mathrm{He}_a(r_x)\mathrm{He}_d(r_y)$ in absolute value by
\[
 \sum_{j=0}^a \binom aj b^j\sqrt{(a-j)!\,d!}.
\]
No independence of $\delta$ is needed. Terms involving only the free transverse component have exact zero mean unless constant. Round each radical upward with an integer square root and sum all residual weights including exterior modes. The four residual ceilings are $.0000012833$, $.0000017115$, $.0000050662$ and $.0000051256$ in table order. At full amplitude both fine complex rectangles lie in their coarser counterparts ($5,8,10$), and symmetry, rather than numerical rounding to zero, proves the null for a pure hidden frequency. As a separate non-enclosed check, for $V=-2\cos(2X)$ and $\tau=.5$ the gains for the $\sin(2X)$ channel (one quarter of the $A$ channel) at $k=1,2,4,8,16,32$ were $.223159,.174074,.072949,.020897,.005396,.001360$. The scaled value $32^2J_{32}/4\simeq1.39213$ compares with the analytic limit $R_0/4=1.39555$.

Figure~\ref{fig:shear} distinguishes the tangent calculation from the finite-amplitude forward check.

\par\medskip\noindent\begin{minipage}{\linewidth}
\centering\includegraphics[width=\linewidth]{figures/04-shear-readouts.pdf}
\captionsetup{hypcap=false}\captionof{figure}{Two tests with different potentials and masses. \textbf{A.} For $V=-2\cos(2X)$, $\tau=.5$, points give the non-enclosed tangent calculation for the $\sin(2X)$ channel. The rescaled gain approaches the dashed analytic limit $R_0/4$. \textbf{B.} For $V=-\cos X/2$, $\tau=1/16$, the bars enclose $\Re M_1$ for full input and twice $\Re M_1$ for half input. Both intervals are narrower than their end-cap strokes. Their separation rules out linear scaling at these inputs. Neither panel tests inversion at those amplitudes.}\label{fig:shear}
\end{minipage}\par\medskip

\section{Scope of the inference}
The scalar heat formula is low-dimensional in its \emph{readout}, not in the interacting diffusion whose heat it measures. Its price is a shrinking contrast, a growing applied force, a known clock and strict control of phase. A joint density supports a different conclusion but requires estimating two derivatives. Known feature functions can trade those derivatives for a model assumption. At positive mass the common-drive benchmark bounds both molecular and photon error for a known input, at a very long sufficient exposure. The bounded-force shear experiment identifies unknown driving only with registered paired positions, known baths and a local finite-dimensional model. Neither argument supplies photon budgets for the shear inverse, a general fixed-mass estimator, a thermal calibration for omitted variables, or an operating window in a real instrument.

\Needspace{7\baselineskip}
\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra 6.2 Ultra and generative AI assisted with mathematical derivations, literature analysis, critique, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.


\begin{thebibliography}{99}\small
\bibitem{dcp} L. Da Costa and G. A. Pavliotis, The entropy production of stationary diffusions, \arx{2212.05125}.
\bibitem{bross} A. Brossollet and G. Biroli, Entropy production from density field theories for interacting particles systems, \arx{2507.15131}.
\bibitem{maes} C. Maes, K. Neto\v{c}n\'y and B. M. Shergelashvili, Nonequilibrium relation between potential and stationary distribution for driven diffusion, \emph{Phys. Rev. E} \textbf{80} (2009), 011121. \doi{10.1103/PhysRevE.80.011121}.
\bibitem{zhang} M. Zhang and G. Szamel, Effective temperatures of a driven, strongly anisotropic Brownian system, \emph{Phys. Rev. E} \textbf{83} (2011), 061407. \doi{10.1103/PhysRevE.83.061407}.
\bibitem{gao} Q. Gao, H.-M. Chun and J. M. Horowitz, Thermodynamic constraints on kinetic perturbations of homogeneous driven diffusions, \arx{2404.09860}.
\bibitem{duncan} A. B. Duncan and G. A. Pavliotis, Brownian motion in an $N$-scale periodic potential, \arx{1605.05854}.
\bibitem{hansen} L. P. Hansen and J. A. Scheinkman, Back to the future: generating moment implications for continuous-time Markov processes, \emph{Econometrica} \textbf{63} (1995), 767--804. \doi{10.2307/2171800}.
\bibitem{lorch} L. Lorch, A. Krause and B. Sch\"olkopf, Causal modeling with stationary diffusions, \emph{PMLR} \textbf{238} (2024), 1927--1935. \href{https://proceedings.mlr.press/v238/lorch24a.html}{PMLR:v238/lorch24a}.
\bibitem{zweig} A. Zweig, Z. Lin, E. Azizi and D. Knowles, Towards identifiability of interventional stochastic differential equations, \arx{2505.15987}.
\bibitem{lu} Z. Lu, \L. Ku\'smierz and S. Mihalas, Identifying stochastic dynamics from non-sequential data (DyNoSeD), \emph{Chaos} \textbf{36} (2026), 021101. \doi{10.1063/5.0314136}.
\bibitem{roussel} J. Roussel and G. Stoltz, Spectral methods for Langevin dynamics and associated error estimates, \emph{ESAIM Math. Model. Numer. Anal.} \textbf{52} (2018), 1051--1083. \doi{10.1051/m2an/2017044}.
\bibitem{colloid} E. Cereceda-L\'opez, A. P. Antonov, A. Ryabov, P. Maass and P. Tierno, Overcrowding induces fast colloidal solitons in a slowly rotating potential landscape, \emph{Nat. Commun.} \textbf{14} (2023), 6448. \doi{10.1038/s41467-023-41989-x}.
\bibitem{flusser} J. Flusser, M. L\'ebl, F. \v Sroubek, M. Pedone and J. Kostkov\'a, Blur invariants for image recognition, \emph{Int. J. Comput. Vis.} \textbf{131} (2023), 2298--2315. \doi{10.1007/s11263-023-01798-7}.
\bibitem{rzehak} R. Rzehak and W. Zimmermann, Inertial effects in Brownian motion of a trapped particle in shear flow, \emph{Physica A} \textbf{324} (2003), 495--508. \doi{10.1016/S0378-4371(03)00058-X}.
\bibitem{holzer} L. Holzer, J. Bammert, R. Rzehak and W. Zimmermann, Dynamics of a trapped Brownian particle in shear flows, \arx{0911.3264}.
\bibitem{mangeat} M. Mangeat, Y. Amarouchene, Y. Louyer, T. Gu\'erin and D. S. Dean, The role of non-conservative scattering forces and damping on Brownian particles in optical traps, \arx{1812.09188}.
\bibitem{boi} S. Boi, A. Mazzino and P. Muratore-Ginanneschi, Eddy diffusivities of inertial particles in random Gaussian flows, \arx{1611.02747}.
\bibitem{jps} R. Joubaud, G. A. Pavliotis and G. Stoltz, Langevin dynamics with space-time periodic nonequilibrium forcing, \arx{1403.1883v2}.
\end{thebibliography}
\end{document}